\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{21,54,80}
\definecolor{link}{RGB}{10,83,119}
\usepackage[colorlinks,linkcolor=ink,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Propagation of approximate Cauchy preservation from a positive-area test set},pdfauthor={Etsuo Kato},
 pdfsubject={Quantitative stability of Cauchy preservation by Markov kernels},
 pdfkeywords={Cauchy distribution, Markov kernel, propagation of smallness, harmonic measure, stability}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\vspace{-1.5em}\color{ink}\bfseries Propagation of approximate Cauchy\\preservation from a positive-area test set}
\author{Etsuo Kato}
\date{3 January 2027}
\newcommand{\proofstep}[1]{\par\addvspace{\smallskipamount}\noindent\textbf{#1}}
\begin{document}
\maketitle
\begin{abstract}
A common Markov kernel acts on a family of Cauchy input laws. If its outputs are within $\epsilon$ of the Cauchy family on a test set of prescribed positive area, then the error on the entire compact parameter rectangle is $O(\epsilon^\theta)$, uniformly over kernels and test sets. This holds separately for Kolmogorov and total variation distance. After normalizing one output, we propagate probabilities of test events directly. We prove that one exactly preserving channel approximates all outputs on the rectangle with error $O(\epsilon^\beta)$ for some $\beta>0$. Even when the entire rectangle $R$ is tested, the supremum of admissible single-channel exponents is strictly less than $\arccos(D_R)/\pi$, where $D_R$ is the pseudohyperbolic diameter of $R$.
\end{abstract}

\begingroup\small\noindent

\endgroup

\section{Two approximation problems}\label{sec:1}

For $z=m+is\in\mathbb H=\{s>0\}$ let $\mathsf C_z$ have density
\[
p_z(x)=\frac{s}{\pi((x-m)^2+s^2)}.
\]
Let $K$ be a Borel Markov kernel from $\mathbb R$ to $\mathbb R$ and write $\nu_z=\mathsf C_z K$. For probability measures set
\[
d_{\mathrm{Kol}}(P,Q)=\sup_{t\in\mathbb R}|P((-\infty,t])-Q((-\infty,t])|,\qquad
 d_{\mathrm{TV}}(P,Q)=\sup_{A\in\mathcal B(\mathbb R)}|P(A)-Q(A)|.
\]
For either choice $d$, put $e_d(z)=\inf_{w\in\mathbb H}d(\nu_z,\mathsf C_w)$.
This vanishes exactly for nondegenerate Cauchy outputs. Indeed, uniform convergence of Cauchy distribution functions gives a continuous limiting distribution function. Its values at two finite points can be chosen distinct and strictly between zero and one. Applying $u\mapsto\tan(\pi(u-1/2))$ at these points recovers the limiting positive slope and finite intercept of $(x-m)/s$, hence both parameters. This also covers total variation since $d_{\mathrm{Kol}}\le d_{\mathrm{TV}}$.

\begin{theorem}\label{th:1}
Fix a closed axis-parallel rectangle $R\Subset\mathbb H$ of positive area and $0<a\le |R|$, where area is Lebesgue measure in $(m,s)$. There exist $C<\infty$ and $0<\theta<1$ depending only on $R,a$ such that for either distance, any measurable $E\subset R$ with $|E|\ge a$, and any $\epsilon\ge0$,
\begin{equation}\label{eq:1}
\sup_E e_d\le\epsilon \quad\Longrightarrow\quad
 \sup_R e_d\le C\epsilon^\theta.
\end{equation}
The same distance is used on both sides.
\end{theorem}

Letac \cite{Letac} studied exact preservation by measurable functions. For kernels, \cite[Theorem 6.1 and Corollary 6.2]{Kato} give the classification and the positive-area criterion. Theorem~\ref{th:1} quantifies the latter on compact regions, since any two compact test and target regions in $\mathbb H$ fit inside one rectangle. The comparison parameter in \eqref{eq:1} may vary freely with $z$. Proposition~\ref{th:3} requires all comparisons to arise from one kernel preserving the family on the entire half-plane. When $E=R$, \eqref{eq:1} holds with exponent one by definition. Even in this case, Proposition~\ref{th:7} bounds the exponent for a single channel by $\arccos(D_R)/\pi<1/2$, where $D_R$ is the pseudohyperbolic diameter of $R$ defined in Section~\ref{sec:5.2}. Proposition~\ref{th:8} proves that for each fixed rectangle the supremum of admissible exponents lies strictly below this bound.

\section{An elementary propagation estimate}\label{sec:2}

Apraiz, Escauriaza, Wang and Zhang \cite[Theorem 4]{Apraiz} give an estimate on balls from the average of the absolute value on a measurable subset. They credit Vessella \cite{Vessella} for that estimate. Cauchy estimates give the required factorial derivative bounds here. We include the rectangle argument to specify the uniformity needed for a family indexed by output events.

\begin{lemma}\label{th:2}
Suppose a complex-valued function $f$ on $R$ extends holomorphically to a fixed complex neighborhood in the two complexified real coordinates, with modulus at most $B$. If $|f|\le b\le B$ on a measurable $E\subset R$ with $|E|\ge a$, then $\sup_R|f|\le C B^{1-\theta}b^\theta$ where $C$ and $0<\theta<1$ depend only on the neighborhood, rectangle and area bound.
\end{lemma}

\begin{proof}
If $B=0$ the claim is immediate. Otherwise divide by $B$. We first work on a line segment of length $\ell$ with complex disks of radius $4\ell$ about all its points. If the good subset has length at least $\lambda\ell$, choose $n+1$ points there separated by $\lambda\ell/[3(n+1)]$. Greedy selection works since each deletion removes at most twice that spacing. Order them. The Lagrange basis polynomials have sum of absolute values bounded on the segment by
\[
\left(\frac{3(n+1)}{\lambda}\right)^n
 \sum_{j=0}^n\frac1{j!(n-j)!}\le (C_0/\lambda)^n
 \quad(n\ge1).
\]
The interpolation remainder is bounded by $2\cdot 4^{-(n+1)}$ by Cauchy's derivative estimate and the real remainder formula applied to both components (or take radii increasing to $4\ell$). For $b>0$ take $n=\lfloor\log(B/b)/\log(4C_0/\lambda)\rfloor$. The normalized error is at most $4(b/B)^{\log 4/\log(4C_0/\lambda)}$, using the trivial bound if $n=0$. For $b=0$ use positive upper bounds decreasing to zero.

Tile $R$ by finitely many equal rectangles with side lengths so small that the segment argument applies even on two adjacent tiles along either coordinate. Some tile has good fraction at least $\lambda=a/|R|$. On a fraction at least $\lambda/2$ of its horizontal slices the good fraction is at least $\lambda/2$, by integration. Apply the segment bound on those slices and then on every vertical slice. To reach an adjacent tile apply the segment bound across the shared side with good fraction $1/2$. Finitely many steps suffice. Constants can be increased whenever the propagated estimate exceeds the trivial bound. \end{proof}

\section{Propagation of event probabilities}\label{sec:3}

\begin{proof}[Proof of Theorem~\ref{th:1}]
It suffices to consider $0<\epsilon\le1/(8\pi)$, since both distances are at most one and the zero case follows by a limit. Choose $z_0\in E$ and a comparison law there of error at most $2\epsilon$. Apply to all outputs the increasing affine map sending that law to $\mathsf C_i$. This preserves both distances and the family. Keep the notation $\nu_z,K$ for the normalized objects.

Write $T(y)=(y-i)/(y+i)$ and $M_n(z)=\int T(y)^n\,d\nu_z(y)$ for $n\ge1$, with $M=M_1$. By change of variables, $T_*\mathsf C_w$ is harmonic measure at $u=T(w)$ with density
\[
P_u(\xi)=\frac{1-|u|^2}{(1-u\bar\xi)(1-\bar u\xi)}
\]
relative to normalized arc length $\sigma$ on the unit circle. Its $n$th moment is $u^n$ by the Poisson formula. Since the variation of $T^n$ along the line is $2\pi n$, integration by parts gives
\begin{equation}\label{eq:2}
|M_n(z)-T(w)^n|\le 2\pi n\,d_{\mathrm{Kol}}(\nu_z,\mathsf C_w).
\end{equation}
In particular $|M(z_0)|\le4\pi\epsilon\le1/2$. The ratio $p_z(x)/p_{z_0}(x)$ extends to a positive continuous function on $R\times R\times(\mathbb R\cup\{\infty\})$. Its minimum $c_R>0$ gives $\nu_z\ge c_R\nu_{z_0}$. Splitting off this submeasure yields
\begin{equation}\label{eq:3}
|M(z)|\le 1-c_R/2=:r<1\quad(z\in R).
\end{equation}

For any Borel $h$ with $|h|\le1$, the function $\int h\,d\nu_z$ extends holomorphically in $(m,s)$ to a fixed complex neighborhood of $R$. Indeed, the two factors $x-m\pm is$ stay away from zero there for real $x$ and grow linearly at infinity, giving an integrable majorant $C_R/(1+x^2)$ for the source density. The bound is independent of $h,K$. On a smaller conjugation-invariant neighborhood $U$, Cauchy estimates and \eqref{eq:3} give $|M|,|M^\#|\le q=(1+r)/2$, where $M^\#(Z)=\overline{M(\bar Z)}$ in the two complex coordinates. Both $U$ and $q$ depend only on $R$.

For $A$ a half-line $(-\infty,t]$ in the Kolmogorov case or any Borel set in the total variation case, consider
\[
G_A(z)=\nu_z(A)-\mathsf C_{T^{-1}(M(z))}(A).
\]
The second term extends to $U$ as
\[
\int_{T(A)}\frac{1-MM^\#}{(1-M\bar\xi)(1-M^\#\xi)}\,d\sigma(\xi).
\]
Thus $G_A$ is holomorphic there with a common bound since the denominator has modulus at least $(1-q)^2$.

On $E$ take at each state a comparison law $\mathsf C_{w_*}$ of error at most $2\epsilon$. By \eqref{eq:2}, $|T(w_*)-M|\le4\pi\epsilon$. Restrict first to $4\pi\epsilon\le q-r$. On $|u|\le q$ the real gradient of $P_u(\xi)$ is uniformly bounded in $\xi$, so the two comparison laws differ in total variation by at most $C_R\epsilon$. Hence $|G_A|\le C_R\epsilon$ on $E$. Applying Lemma~\ref{th:2} with the same bounds for every $A$ and then taking the supremum gives
\begin{equation}\label{eq:4}
\sup_R d(\nu_z,\mathsf C_{T^{-1}(M(z))})\le C\epsilon^\theta .
\end{equation}
Larger errors are absorbed by increasing $C$. Undoing the normalization proves \eqref{eq:1}. \end{proof}

\section{A single exactly preserving channel}\label{sec:4}

\begin{proposition}\label{th:3}
For the same $R,a$ as in Theorem~\ref{th:1} there are $C<\infty$ and $\beta>0$ depending only on $R,a$ with the following property. For either distance $d$, every Borel Markov kernel $K$, every measurable $E\subset R$ with $|E|\ge a$ and every $\epsilon\ge0$, if $\sup_E e_d\le\epsilon$, then there exist a holomorphic or antiholomorphic self-map $F$ of $\mathbb H$ (constants allowed) and a Borel Markov kernel $L$ such that
\begin{equation}\label{eq:5}
\mathsf C_z L=\mathsf C_{F(z)}\quad(z\in\mathbb H),\qquad
 \sup_{z\in R}d(\nu_z,\mathsf C_z L)\le C\epsilon^\beta.
\end{equation}
The estimate concerns output laws and gives no uniform comparison of individual rows $K(x,\cdot)$ and $L(x,\cdot)$.
\end{proposition}

We first select a single orientation on $R$. The second step extends the approximation to a holomorphic map bounded by one on the full disk.

\subsection{Choosing an orientation}\label{sec:4.1}

\begin{lemma}\label{th:4}
In the normalization of Section~\ref{sec:3}, for sufficiently small $\epsilon>0$ one of $V=M$ and $V=\overline M$ satisfies $\sup_R|\bar\partial V|\le C\epsilon^\kappa$ with $C,\kappa>0$ depending only on $R,a$.
\end{lemma}

\begin{proof}
Each $M_n$ is harmonic on $\mathbb H$ as a Poisson integral. Put $D_2=M_2-M^2$. Apply \eqref{eq:2} with $n=2$ and $w=T^{-1}(M(z))$ in \eqref{eq:4}. This gives the first bound below on all of $R$, even when $E$ varies. The identity follows by differentiation.
\begin{equation}\label{eq:6}
\sup_R|D_2|\le C\epsilon^\theta,\qquad
 \Delta D_2=-8(\partial M)(\bar\partial M),
\end{equation}
where $\partial=(\partial_m-i\partial_s)/2$ and $\bar\partial=(\partial_m+i\partial_s)/2$.

Let $R_0$ be the concentric rectangle of half the side lengths. Fourth derivatives of $D_2$ are uniformly bounded on $R$ by Section~\ref{sec:3}. Let $\eta=\epsilon^{\theta/4}$, which is at most one quarter of the shorter side of $R$ for sufficiently small $\epsilon$. Centered second differences in each coordinate give
\[
\sup_{R_0}|\Delta D_2|\le C(\epsilon^\theta\eta^{-2}+\eta^2)
 \le C\epsilon^{\theta/2}.
\]
By \eqref{eq:6} the sets where $|\partial M|$ or $|\bar\partial M|$ is at most $C\epsilon^{\theta/4}$ cover $R_0$ for a suitable $C$. One has area at least $|R_0|/2=|R|/8$. Both derivatives have uniformly bounded holomorphic extensions in the complexified real coordinates on a smaller fixed neighborhood of $R$. Apply Lemma~\ref{th:2} with area bound $|R|/8$ to the derivative small on the larger set. Since $\bar\partial\overline M=\overline{\partial M}$, this proves the claim. \end{proof}

\subsection{From harmonic to bounded analytic approximation}\label{sec:4.2}

The next lemma uses the dual approach to analytic extremum problems developed in \cite{Macintyre,Rogosinski}. We give the measure argument in detail. It controls the effect of every negative frequency separately.

\begin{lemma}\label{th:5}
Let $H$ be complex harmonic on $\mathbb D$ with $|H|\le1$. Write
\[
H(\zeta)=f(\zeta)+\overline{g(\zeta)},\qquad
 g(\zeta)=\sum_{j\ge1}g_j\zeta^j,
\]
where $f,g$ are holomorphic. For $0<t<1$ there is a holomorphic $\Psi$ on $\mathbb D$ with $\|\Psi\|_\infty\le1$ such that
\begin{equation}\label{eq:7}
\sup_{|\zeta|\le t}|H(\zeta)-\Psi(\zeta)|
 \le \left(1+\frac1{1-t}\right)\sum_{j\ge1}|g_j|t^j.
\end{equation}
In particular, if $g_1=\cdots=g_n=0$, the error is at most $C_t t^{n+1}$.
\end{lemma}

\begin{proof}
The decomposition follows by integrating the holomorphic derivatives $\partial H$ and $\overline{\bar\partial H}$ on the disk. On a circle of radius $v<1$, the Fourier coefficient of order $-j$ is $\overline{g_j}v^j$. Thus $|g_j|\le1$ by letting $v\uparrow1$.

Put $Q=\{|\zeta|\le t\}$ and let $\mathcal B$ be the restrictions to $Q$ of the closed unit ball of $H^\infty(\mathbb D)$. This is a compact convex subset of $C(Q)$ by Montel's theorem. For a complex measure $\mu$ on $Q$ with total variation norm at most one, set
\[
\Lambda=\sup_{\Psi\in\mathcal B}\operatorname{Re}\int_Q\Psi\,d\mu.
\]
By Hahn--Banach separation and the Riesz representation theorem, the distance of $H|_Q$ to $\mathcal B$ is the supremum of $\operatorname{Re}\int_Q H\,d\mu-\Lambda$ over these measures. Indeed, a ball about $H|_Q$ of any smaller radius can be separated from $\mathcal B$, and every continuous real linear functional is the real part of a complex linear one of equal norm. Compactness gives attainment of the distance.

\proofstep{A representing measure on the circle.} On analytic polynomials with the supremum norm on $\mathbb T$, the functional $p\mapsto\int_Q p\,d\mu$ has norm $\Lambda$. Rotation by a scalar phase allows the real part in the supremum. For the reverse approximation, dilate any admissible $\Psi$ to $\Psi(v\,\cdot)$, approximate uniformly on the closed unit disk by Taylor polynomials and divide by the maximum of one and their norms. Then let $v\uparrow1$. Extend the polynomial functional to $C(\mathbb T)$ with unchanged norm by Hahn--Banach. Its representing measure $\lambda$ satisfies
\[
\|\lambda\|=\Lambda,\qquad
 \int_{\mathbb T}p\,d\lambda=\int_Q p\,d\mu
\]
for every analytic polynomial. Write $d\lambda=\omega\,d|\lambda|$ with $|\omega|=1$ almost everywhere for $|\lambda|$. Choose polynomials $p_m$ of norm at most one with $\operatorname{Re}\int p_m\,d\lambda\to \Lambda$. Then
\[
\int |p_m\omega-1|^2\,d|\lambda|
 \le 2\Lambda-2\operatorname{Re}\int p_m\,d\lambda\longrightarrow0.
\]
Consequently $p_m\to\bar\omega$ in $L^1(|\lambda|)$, also valid trivially if $\Lambda=0$.

\proofstep{Moment bounds.} Since $d|\lambda|=\bar\omega\,d\lambda$, we may approximate $d|\lambda|$ by $p_m\,d\lambda$ in total variation norm. Applying the representation to $\xi^jp_m$ gives, for every integer $j\ge0$,
\[
\left|\int_{\mathbb T}\xi^j\,d|\lambda|\right|
 =\lim_m\left|\int_Q\zeta^j p_m(\zeta)\,d\mu\right|\le t^j.
\]
Since $|\lambda|$ is positive, the same bound holds with $-j$ on the left. All coefficients of $p_m$ have modulus at most one. Expanding $\overline{p_m}$ on the circle and using $\overline{p_m}\to\omega$ in $L^1(|\lambda|)$ gives
\begin{equation}\label{eq:8}
\left|\int_{\mathbb T}\xi^{-j}\,d\lambda\right|
 =\lim_m\left|\int_{\mathbb T}\xi^{-j}\overline{p_m(\xi)}\,d|\lambda|\right|
 \le\sum_{\ell\ge0}t^{j+\ell}=\frac{t^j}{1-t}.
\end{equation}

\proofstep{Comparison.} For $0<v<1$, integrate $H(v\,\cdot)$ against $\mu$ and $\lambda$. The analytic parts agree by uniform Taylor approximation. For each conjugate term the two moments have moduli at most $t^j$ and $t^j/(1-t)$ by the support of $\mu$ and \eqref{eq:8}. Since $|\int_{\mathbb T}H(v\xi)\,d\lambda|\le \Lambda$, we obtain
\[
\operatorname{Re}\int_Q H(v\zeta)\,d\mu-\Lambda
 \le\left(1+\frac1{1-t}\right)\sum_{j\ge1}|g_j|(vt)^j .
\]
Let $v\uparrow1$ on $Q$ and take the supremum over $\mu$. This proves \eqref{eq:7} and the last assertion follows by a geometric sum. \end{proof}

\subsection{Proof of Proposition~\ref{th:3}}\label{sec:4.3}

For zero error take $L=K$ by \cite[Corollary 6.2 and Theorem 6.1]{Kato}. For sufficiently small positive $\epsilon$, normalize as in Section~\ref{sec:3} and choose $V$ by Lemma~\ref{th:4}. Map $\mathbb H$ to the disk by $S(z)=(z-z_c)/(z-\bar z_c)$ with $z_c$ the center of $R$. Fix radii depending only on $R$ with
\[
0<\rho_0<\rho_1<1,\qquad
 \{|\zeta|\le\rho_0\}\subset S(R)\subset\{|\zeta|\le\rho_1\}.
\]
The function $H=V\circ S^{-1}$ is harmonic and bounded by one on the disk. In the notation of Lemma~\ref{th:5} the chain rule gives $|g'|\le C\epsilon^\kappa$ on $S(R)$. Integrating from $0=S(z_c)$ along radial segments in the inner disk and using $g(0)=0$ gives $\sup_{|\zeta|\le\rho_0}|g|\le C\epsilon^\kappa$. Cauchy's estimate and Lemma~\ref{th:5} give
\[
|g_j|\le\min(1,C\epsilon^\kappa\rho_0^{-j}).
\]
Set $n=\lfloor\kappa\log(1/\epsilon)/\log(1/\rho_0)\rfloor$. Splitting \eqref{eq:7} at $n$ for $t=\rho_1$ gives a holomorphic $\Psi$ of norm at most one with
\begin{equation}\label{eq:9}
\sup_{S(R)}|\Psi-H|
 \le C\left(\epsilon^\kappa(\rho_1/\rho_0)^n+\rho_1^{n+1}\right)
 \le C\epsilon^\delta,\qquad
 \delta=\kappa\frac{\log(1/\rho_1)}{\log(1/\rho_0)}>0 .
\end{equation}
Both sums are geometric since $\rho_1/\rho_0>1$ and $\rho_1<1$. By \eqref{eq:3}, $|\Psi|\le q<1$ on $S(R)$ for small enough $\epsilon$. The maximum modulus principle then gives $\Psi(\mathbb D)\subset\mathbb D$.

Take $W=\Psi\circ S$ if $V=M$ and $W=\overline{\Psi\circ S}$ otherwise. The Lipschitz estimate of Section~\ref{sec:3}, \eqref{eq:4} and \eqref{eq:9} give \eqref{eq:5} for the normalized outputs with map $T^{-1}\circ W$ and $\beta=\min(\theta,\delta)$. Postcompose with the inverse output affine map to obtain $F$. By \cite[Theorem 6.1]{Kato} this map is realized by a single kernel $L$. For larger $\epsilon$ a constant comparison suffices after enlarging~$C$. \qed

\section{Counterexamples and limits of the estimates}\label{sec:5}

\subsection{An upper bound on the propagation exponent}\label{sec:5.1}

\begin{proposition}\label{th:6}
Use the input coordinate $S$ of Section~\ref{sec:4}. Suppose $E=S^{-1}(\{|\zeta|\le\rho\})\subset R$ and $R$ contains a point with $|S(z)|=\rho'$, where $0<\rho<\rho'<1$. For $a\le |E|$, any exponent in \eqref{eq:1} valid uniformly over all kernels and measurable test sets of area at least $a$ for either distance satisfies
\[
\theta\le\frac{\log\rho'}{\log\rho}<1 .
\]
The same upper bound applies to $\beta$ in \eqref{eq:5}, since $e_d(z)\le d(\nu_z,\mathsf C_zL)$ for any exactly preserving~$L$.
\end{proposition}

\begin{proof}
Fix $\alpha=\rho/4$. For integers $k\ge2$ and $\xi=S(x)$ on the input boundary let
\[
u_k(\xi)=\alpha(\xi+\xi^{-k}),\qquad
 K_k(x,\cdot)=\mathsf C_{T^{-1}(u_k(\xi))}.
\]
These are Borel kernels since $|u_k|\le2\alpha<1$. In this example take moments without an output normalization. Under $\mathsf C_z$, the variable $\xi$ has harmonic measure at $\zeta=S(z)$. Hence $M_n$ is the Poisson extension of $u_k^n$. In particular,
\[
M=\alpha(\zeta+\bar\zeta^k),\qquad
 D_2=2\alpha^2\bar\zeta^{k-1}(1-|\zeta|^2).
\]
By \eqref{eq:2} and $|M^2-v^2|\le2|M-v|$ for $|v|\le1$, we have $|D_2|\le8\pi e_{\mathrm{Kol}}$. At the chosen outer point both defects are therefore at least $\alpha^2(1-(\rho')^2)(\rho')^{k-1}/(4\pi)$.

For the matching inner estimate put $D_n=M_n-M^n$. In the binomial expansions the terms with no negative frequency factor cancel. For $1\le j\le n$ the remaining difference, before multiplication by $\alpha^n\binom nj$, is
\[
\mathcal P(\xi^{n-(k+1)j})(\zeta)-\zeta^{n-j}\bar\zeta^{kj},
\]
where $\mathcal P$ denotes Poisson extension. On $|\zeta|\le\rho$ each term has modulus at most $\rho^{k+1-n}$, since $|n-(k+1)j|\ge k+1-n$ and $n-j+kj\ge k+1-n$. The bound remains valid when the exponent is negative. Thus
\[
|D_n|\le2\rho^{k+1}(2\alpha/\rho)^n.
\]
The output circle density is a mixture of Poisson densities with parameters of modulus at most $2\alpha$, so its Fourier series converges absolutely, as does that of $P_M$. Their difference has zero mean and nonconstant coefficients $D_n$ and their conjugates. Half its $L^1(\sigma)$ norm is at most $\sum_{n\ge1}|D_n|\le 2\rho^{k+1}$. This bounds both defects throughout $E$. Applying \eqref{eq:1} and taking $k$th roots as $k\to\infty$ gives $\rho'\le\rho^\theta$. \end{proof}

\subsection{A diameter bound for a single channel}\label{sec:5.2}

Define the pseudohyperbolic diameter of $R$ by
\[
D_R=\max_{z,w\in R}\left|\frac{z-w}{z-\bar w}\right|.
\]
Compactness and positive area give $0<D_R<1$.

\begin{proposition}\label{th:7}
For either distance, even if \eqref{eq:5} is required only for $E=R$, every exponent uniform over kernels satisfies
\begin{equation}\label{eq:10}
\beta\le \frac{\arccos D_R}{\pi}<\frac12.
\end{equation}

\end{proposition}
\begin{proof}
The construction keeps the product of two functions uniformly small while allowing each to have a large derivative near a different point. The orientation of a single exact channel forces it to miss one of these derivatives.

\proofstep{Two interior points.} Choose distinct $z_-,z_+\in\operatorname{int}R$ and put $d_0=|(z_+-z_-)/(z_+-\bar z_-)|$. Let $0<\tau<1$ satisfy $d_0=2\tau/(1+\tau^2)$. A conformal coordinate $\Phi:\mathbb H\to\mathbb D$ sends $z_\pm$ to $\pm \tau$. Indeed, rotate $(z-z_-)/(z-\bar z_-)$ so that $z_+$ goes to $d_0$, then apply $w\mapsto(w-\tau)/(1-\tau w)$. Fix $h>0$ so that both closed disks of radius $h$ centered at $\pm \tau$ lie in $\Phi(R)$.

For $0<v<1$ define
\[
A_v(\zeta)=\frac{2}{\pi i}\log\frac{1+iv\zeta}{1-iv\zeta},
 \qquad b_v=\frac4\pi\arctan(v\tau).
\]
Equivalently, $A_v(\zeta)=(4/\pi)\arctan(v\zeta)$ with the branch vanishing at zero, so $A_v$ is odd. The fraction lies in the right half-plane on a neighborhood of the closed disk. With the principal logarithm this gives $|\operatorname{Re} A_v|<1$, $A_v(\pm \tau)=\pm b_v$ and $A_v'(\pm \tau)=4v/(\pi(1+v^2\tau^2))=:c_v>0$.

\proofstep{Uniform pointwise error.} Fix $\alpha=1/4$. For $\lambda\ge1$ set
\[
f=\alpha\exp(\lambda(A_v-1)),\qquad
 g=\alpha\exp(\lambda(-A_v-1)),\qquad
 u=f+\bar g .
\]
On the closed disk $|f|,|g|\le\alpha$ and $|f\bar g|=\alpha^2e^{-2\lambda}$. Define the Borel kernel
\[
K(x,\cdot)=\mathsf C_{T^{-1}(u(\Phi(x)))}.
\]
Here $|u|\le1/2$. In the coordinate $\zeta=\Phi(z)$, the moments of the output are $M_n=\mathcal P(u^n|_{\mathbb T})$ since $\Phi_*\mathsf C_z$ is harmonic measure at $\zeta$. In particular $M=u$ by harmonicity. In $M_n-M^n$ the pure powers of $f$ and $\bar g$ cancel. Each mixed product before its binomial coefficient has modulus at most $\alpha^n e^{-2\lambda}$ on the closed disk. Its Poisson extension from the boundary obeys the same bound. Thus
\[
|M_n-M^n|\le 2(2\alpha)^n e^{-2\lambda}\quad(n\ge2).
\]
The Fourier comparison in Section~\ref{sec:5.1} uses only that the circle parameters of the rows and the comparison law have a common modulus bound strictly below one. Here that bound is $1/2$. Comparing with $\mathsf C_{T^{-1}(M)}$ therefore gives
\begin{equation}\label{eq:11}
\sup_{\mathbb H} e_d\le 2 e^{-2\lambda}\sum_{n\ge2}2^{-n}=e^{-2\lambda}.
\end{equation}

Estimate \eqref{eq:11} holds on the entire half-plane. Section~\ref{sec:5.3} exploits the fact that the test hypothesis only requires a bound on $R$.

\proofstep{Error for one exact channel.} By \cite[Theorem 6.1]{Kato} its first moment $M_F=T\circ F\circ \Phi^{-1}$ is holomorphic or antiholomorphic. If it is holomorphic, the Fourier coefficient of order $-1$ of $M-M_F$ on $\zeta=-\tau+h e^{i\varphi}$ equals $h\overline{g'(-\tau)}$. If it is antiholomorphic, the coefficient of order $+1$ on $\zeta=\tau+h e^{i\varphi}$ equals $hf'(\tau)$. These identities follow by Taylor expansion about the respective centers. Either coefficient has modulus $h\alpha c_v\lambda e^{-\lambda(1-b_v)}$. By \eqref{eq:2} with $n=1$ and $w=F(z)$,
\begin{equation}\label{eq:12}
2\pi\sup_{z\in R}d(\nu_z,\mathsf C_zL)
 \ge \sup_{\Phi(R)}|M-M_F|
 \ge h\alpha c_v\lambda e^{-\lambda(1-b_v)}.
\end{equation}
Apply \eqref{eq:5} with $\epsilon=e^{-2\lambda}$ using \eqref{eq:11}. Keeping the points and $v$ fixed, take logarithms in \eqref{eq:12}, divide by $\lambda$ and let $\lambda\to\infty$. This gives $2\beta\le1-b_v$. Let $v\uparrow1$. Since $2\arctan \tau=\arcsin d_0$,
\[
\beta\le\frac12-\frac2\pi\arctan \tau=\frac{\arccos d_0}{\pi}.
\]
Interior pairs approach a maximizing pair by continuity. This proves \eqref{eq:10}. \end{proof}

\proofstep{Consequences.} Direct substitution of a rotated Cayley map $\Phi$ gives
\[
\left|\frac{z-w}{z-\bar w}\right|
 =\left|\frac{\Phi(z)-\Phi(w)}{1-\overline{\Phi(w)}\Phi(z)}\right|.
\]
If $R$ contains a closed pseudohyperbolic disk of radius $0<\rho<1$, choose $\Phi$ taking its center to zero. The opposite points $\pm\rho$ then give $D_R\ge2\rho/(1+\rho^2)$. Thus
\[
\beta\le\frac12-\frac2\pi\arctan\rho<\frac{1-\rho}{2},
\]
where strict concavity gives $\arctan\rho>\pi\rho/4$ for $0<\rho<1$. Along any increasing exhaustion of $\mathbb H$ by rectangles, $D_R\to1$ by considering the pairs $i,iy$ for arbitrarily large $y$. Hence no fixed positive exponent works throughout such an exhaustion, even with constants allowed to depend on the rectangle and with $E=R$.

\subsection{Strict improvement on a fixed rectangle}\label{sec:5.3}

\begin{proposition}\label{th:8}
For each $R$ there exists $\gamma_R>0$ such that every exponent in \eqref{eq:5} valid uniformly over kernels for $E=R$ satisfies, for either distance,
\begin{equation}\label{eq:13}
\beta\le \frac{\arccos D_R}{\pi}-\gamma_R .
\end{equation}

\end{proposition}
\begin{proof}
Choose a pair attaining $D_R$ and use the coordinate $\Phi$ of Section~\ref{sec:5.2} for that pair, now allowing endpoints on $\partial R$. Put $Q=\Phi(R)$, so $\pm\tau\in Q$ and $D_R=2\tau/(1+\tau^2)$. Fix $t<1$ with $Q\subset\{|\zeta|\le t\}$. We keep this coordinate fixed. The idea is to increase the two derivatives used in \eqref{eq:12} while controlling the mixed products and their Poisson extensions only on $Q$.

\proofstep{A separating polynomial.} Write $J=\{\xi\in\mathbb T:\operatorname{Re}\xi\ge0\}$. We claim that there exists a complex polynomial $p$ satisfying all three conditions
\begin{equation}\label{eq:14}
\operatorname{Re}p<0\ \text{on }J,\qquad
 \operatorname{Re}(p(\zeta)+p(-\zeta))<0\ \text{on }Q,\qquad
 \operatorname{Re}p(\tau)>0.
\end{equation}
In the real space of finite signed measures on $\mathbb T$ form the cone
\[
\mathcal C=\left\{
 \left(\int_Q(P_\zeta+P_{-\zeta})\,d\mu(\zeta)\right)\sigma+\eta:
 \mu\ge0\text{ on }Q,\ \eta\ge0\text{ on }J
 \right\}.
\]
This convex cone is weak-star closed. Indeed, the total mass is $2\mu(Q)+\eta(J)$. The masses along a weak-star convergent net in $\mathcal C$ are therefore eventually bounded. On this tail, the representing pairs $(\mu,\eta)$ admit a weak-star convergent subnet by compactness. Testing against continuous functions shows that the displayed map is weak-star continuous, so the limit belongs to $\mathcal C$.

The measure $P_\tau\sigma$ is outside the cone. Otherwise its density would coincide on the open left semicircle with the integral density above. Both densities are real analytic on the circle since the Poisson series have coefficients bounded by a constant times $t^{|j|}$. Equality would hold everywhere, contradicting invariance of the integral density under $\xi\mapsto-\xi$ and failure of this invariance for $P_\tau$.

Weak-star separation gives a real continuous function whose integral is nonpositive against every measure in the cone and strictly positive against $P_\tau\sigma$. Testing with point masses for $\eta$ and $\mu$ gives the first two inequalities of \eqref{eq:14} in weak form for its Poisson extension. Subtract a sufficiently small positive constant and approximate the boundary function uniformly by a real trigonometric polynomial. The strict signs persist by compactness and contractivity of Poisson extension. That extension is the real part of an analytic polynomial, proving \eqref{eq:14}.

\proofstep{Perturbation and contour.} With $\Phi$, $Q$, $t$, $\tau$ and $p$ fixed, we first choose the arcs using $c$, then the displacement $s_0$ and a derivative bound $\kappa_0$ valid for all $v$ sufficiently close to one. We next fix $\delta$, then $v$, and finally the interior points $w_\pm$ and their circles. Only $\lambda$ will tend to infinity.

For $0<v<1$, $\delta>0$ and $\lambda\ge1$, put
\[
a_v=A_v+\delta p,\qquad
 f(\zeta)=\alpha e^{\lambda(a_v(\zeta)-1)},\qquad
 g(\zeta)=\alpha e^{\lambda(a_v(-\zeta)-1)},\qquad \alpha=1/4.
\]
On $J$ the perturbation decreases the real part of $A_v$. On the left semicircle $\operatorname{Re}A_v\le0$ by its logarithmic formula. Thus $\operatorname{Re}a_v\le1$ on the closed disk for all sufficiently small $\delta$ by the maximum principle. Consequently $|f|,|g|\le\alpha$ there, and \eqref{eq:14} and oddness of $A_v$ give $|f\bar g|\le\alpha^2 e^{-2\lambda}$ on $Q$.

To control the Poisson extensions we use $g^\#(w)=\overline{g(\bar w)}$. On the unit circle $\bar g(\xi)=g^\#(1/\xi)$. We construct a positively oriented, piecewise smooth contour $\Gamma$ obtained by deforming the circle in $t<|w|<1/t$ such that on $\Gamma$
\begin{equation}\label{eq:15}
|f(w)|,\ |g^\#(1/w)|\le\alpha,\qquad
 |f(w)g^\#(1/w)|\le\alpha^2e^{-2\lambda}.
\end{equation}

Choose $0<c<1$ small enough that both $\operatorname{Re}p(\xi)$ and $\operatorname{Re}p(-\xi)$ are negative for $|\operatorname{Re}\xi|\le c$ on the circle, using \eqref{eq:14} at $\pm i$. Keep these arcs fixed. On the other two arcs write $w=e^{s+i\varphi}$ and set
\[
X_v(s)=\operatorname{Re}A_v(e^{s+i\varphi}),\qquad
 Y_v(s)=\operatorname{Re}A_v(-e^{-s+i\varphi}).
\]
These are the unperturbed real parts for the two factors because $|g^\#(1/w)|=|g(1/\bar w)|$ and $1/\bar w=e^{-s+i\varphi}$. At $s=0$ they sum to zero. Differentiating the arctangent formula gives
\[
X_1'(0)=Y_1'(0)=\frac{2}{\pi\cos\varphi}.
\]
On $|\cos\varphi|\ge c$, the arguments stay away from the imaginary axis for small $|s|$. The principal logarithm in $A_v$ continues throughout these sectors because the fraction has nonzero imaginary part there. Choose $s_0>0$ sufficiently small that $e^{-s_0}>t$ and that, at each endpoint $|\cos\varphi|=c$, both $\operatorname{Re}p(e^{s+i\varphi})$ and $\operatorname{Re}p(-e^{-s+i\varphi})$ remain negative for $|s|\le s_0$. This is possible by continuity. We also take $s_0$ small enough that $X_1'$ and $Y_1'$ retain the sign of $\cos\varphi$ and are bounded away from zero throughout $|\cos\varphi|\ge c$, $|s|\le s_0$. Compactness and uniform convergence of $A_v'$ to $A_1'$ on these sectors as $v\uparrow1$ give a common lower bound $\kappa_0>0$ for $|X_v'|$ and $|Y_v'|$ with the same signs for all $v$ sufficiently close to one.

Move each of the two arcs to $s=-s_0\operatorname{sgn}(\cos\varphi)$ and insert radial connectors at its endpoints. Fix $\delta>0$ so that
\[
\delta\max_{|w|\le e^{s_0}}|p(w)|<\min\{1,\kappa_0s_0/2\},
 \qquad
 \delta |p'(\tau)|<\frac{2}{\pi(1+\tau^2)}.
\]
The first condition ensures $\operatorname{Re}a_v\le1$ on the closed disk as above. The second keeps $a_v'(\tau)$ bounded away from zero for $v$ sufficiently close to one, since $A_v'(\tau)\to4/(\pi(1+\tau^2))$.

On the moved arcs both unperturbed real parts decrease by at least $\kappa_0s_0$, while each perturbation has modulus less than $\kappa_0s_0/2$. On the connectors both unperturbed real parts are nonincreasing in the direction of displacement, and both perturbations have negative real part by the choice of $s_0$. On the fixed arcs the latter sign follows from the choice of $c$. Since each initial real part is at most one and their initial sum is zero, the perturbed real parts on $\Gamma$ are at most one individually and have nonpositive sum. This proves \eqref{eq:15}.

\proofstep{Poisson estimates.} For $1\le j<n$ the extension of the boundary product $f^{n-j}\bar g^j$ at $\zeta\in Q$ equals
\[
\frac{1}{2\pi i}\int_\Gamma
 \frac{1-|\zeta|^2}{(w-\zeta)(1-\bar\zeta w)}
 f(w)^{n-j}g^\#(1/w)^j\,dw .
\]
Indeed, the circle formula follows from $d\sigma=dw/(2\pi i w)$, and the two swept sectors contain no poles of the rational factor or singularities of the continued functions. The rational factor is uniformly bounded for $\zeta\in Q$ on the contour. By \eqref{eq:15} the integral has modulus at most $C\alpha^n e^{-2\lambda}$ with $C$ independent of $n,j,\lambda$.

Use the kernel of Section~\ref{sec:5.2} with $u=f+\bar g$ as just defined. The mixed products on $Q$ obey the same bound as their Poisson extensions, and the pure powers still cancel. The binomial expansion and the Fourier comparison leading to \eqref{eq:11} give
\begin{equation}\label{eq:16}
\sup_R e_d\le C\sum_{n\ge2}(2\alpha)^n e^{-2\lambda}
 \le C' e^{-2\lambda}.
\end{equation}

The constants $C,C'$ in \eqref{eq:16} may depend on $R,p,\delta,v$ and the chosen contour, but are independent of $\lambda$.

\proofstep{A fixed gap.} Write $b_*=(4/\pi)\arctan\tau$. Since $b_v\to b_*$ and $\operatorname{Re}p(\tau)>0$, we can now fix $v<1$ sufficiently close to one to satisfy the preceding estimates and
\[
\operatorname{Re}a_v(\tau)>b_*+\tfrac12\delta\operatorname{Re}p(\tau)=:b_+>b_*.
\]
Choose $w_\pm\in\operatorname{int}Q$ close enough to $\pm\tau$ that $\operatorname{Re}a_v(w_+),\operatorname{Re}a_v(-w_-)>b_+$ and both corresponding derivatives of $a_v$ are nonzero. This is possible since $Q$ is the closure of its interior. Fix small circles about these points inside $Q$. As in \eqref{eq:12}, one of the Fourier coefficients of order $+1$ or $-1$ of $M-M_F$ on these circles has modulus equal to the corresponding radius times $|f'(w_+)|$ or $|g'(w_-)|$. Hence every exact channel has uniform output error at least $c'\lambda e^{-\lambda(1-b_+)}$ on $R$ with $c'>0$ independent of $\lambda$.

All parameters except $\lambda$ are now fixed. Applying \eqref{eq:5} with \eqref{eq:16} and letting $\lambda\to\infty$ gives $2\beta\le1-b_+$. Since $(1-b_*)/2=\arccos(D_R)/\pi$, \eqref{eq:13} follows with $\gamma_R=\delta\operatorname{Re}p(\tau)/4>0$. \end{proof}

The separation argument supplies $p$ qualitatively. It gives no explicit positive lower bound for $\gamma_R$ in terms of $R$.

\subsection{A line segment and a change of metric}\label{sec:5.4}

Fix a vertical segment in $R$ at $m=m_0$. The kernel mixing $x$ and $2m_0-x$ equally preserves every input along this segment. Off that line its output characteristic function
\[
e^{im_0t-s|t|}\cos((m-m_0)t)
\]
has zeros. Thus the output cannot be Cauchy and both defects are positive by Section~\ref{sec:1}. Positive length alone does not suffice.

Now round the input down to a multiple of $1/N$. The distribution function changes by at most the mass of an interval of length $1/N$, so $\sup_R e_{\mathrm{Kol}}\le1/(\pi N\min_R s)$. Every output is supported on a countable set of Cauchy measure zero, hence $e_{\mathrm{TV}}=1$. This rules out a total variation conclusion under a Kolmogorov hypothesis even for $E=R$. Theorem~\ref{th:1} covers total variation on both sides.

\subsection{Further questions}\label{sec:5.5}

The optimal exponents in \eqref{eq:1} and \eqref{eq:5} for fixed $R,a$ remain to be determined. Even for $E=R$, the exact supremum in \eqref{eq:5} and its attainment are open here. Proposition~\ref{th:8} rules out the value in \eqref{eq:10}.

For thinner tests, Section~\ref{sec:3} reduces the problem to uniform propagation for the scalar family $G_A$. In particular, a scalar estimate with a prescribed lower bound on Hausdorff content transfers with the same modulus up to constants. A natural case is content of dimension strictly between one and two. For propagation of analytic functions under finer logarithmic content conditions see Huang, Wang and Wang \cite[Proposition 5.16]{Huang}. Their estimate involves a small parameter and an exponentially growing coefficient. Transferring it from balls with a larger complex polydisk to this rectangle would require rescaling and a covering argument. No power modulus for such tests is claimed here.

\section*{AI assistance}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to develop and verify the mathematical arguments, investigate prior work, draft and revise the manuscript, and prepare and check the \LaTeX{} source and PDF. Its contributions included the representing-measure proof of Lemma~\ref{th:5}, the two-point strip construction in Proposition~\ref{th:7}, and the fixed-coordinate proof and uniform contour estimates in Proposition~\ref{th:8}.

Claude Opus 5.6 (Anthropic) provided AI review of successive drafts. It proposed direct propagation of event probabilities, the total variation extension, the orientation argument, the oscillatory example in Proposition~\ref{th:6}, a dual extremal approach to Proposition~\ref{th:3}, an exponential construction excluding exponent $1/2$, and the polynomial perturbation and contour argument for Proposition~\ref{th:8}.

\begin{thebibliography}{9}

\bibitem{Kato}
E. Kato, \href{https://hexagonmath.org/2612.06807}{A Bayesian characterization of the Cauchy family and the complex logarithm}, Hexagon 2612.06807 (2026).

\bibitem{Vessella}
S. Vessella, \href{https://doi.org/10.1515/form.1999.020}{A continuous dependence result in the analytic continuation problem}, Forum Mathematicum 11 (1999), no. 6, 695--703.

\bibitem{Apraiz}
J. Apraiz, L. Escauriaza, G. Wang and C. Zhang, \href{https://doi.org/10.4171/JEMS/490}{Observability inequalities and measurable sets}, Journal of the European Mathematical Society 16 (2014), no. 11, 2433--2475.

\bibitem{Letac}
G. Letac, \href{https://doi.org/10.1090/S0002-9939-1977-0584393-8}{Which functions preserve Cauchy laws?}, Proceedings of the American Mathematical Society 67 (1977), no. 2, 277--286.

\bibitem{Huang}
S. Huang, G. Wang and M. Wang, \href{https://arxiv.org/abs/2411.11573}{Observability inequality, log-type Hausdorff content and heat equations}, arXiv:2411.11573 (2024).

\bibitem{Macintyre}
A. J. Macintyre and W. W. Rogosinski, \href{https://doi.org/10.1007/BF02398280}{Extremum problems in the theory of analytic functions}, Acta Mathematica 82 (1950), 275--325.

\bibitem{Rogosinski}
W. W. Rogosinski and H. S. Shapiro, \href{https://doi.org/10.1007/BF02392438}{On certain extremum problems for analytic functions}, Acta Mathematica 90 (1953), 287--318.

\end{thebibliography}
\end{document}